\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,microtype}
\usepackage[top=26mm,bottom=26mm,left=27mm,right=27mm,headheight=14pt]{geometry}
\usepackage{array,booktabs,ragged2e}
\usepackage{xcolor,fancyhdr,titlesec,needspace}
\definecolor{ink}{HTML}{163044}
\definecolor{accent}{HTML}{00625F}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
 pdftitle={Sharp Uniform Bounds from Relative Entropy under Regularity Constraints},
 pdfsubject={Exact Lipschitz envelopes, analytic asymptotics, and applications to Abel coordinates},
 pdfkeywords={relative entropy, uniform approximation, Lipschitz density, extremal problem, quantitative stability, analytic strip, Abel coordinate},
 hypertexnames=false,pdfauthor={Etsuo Kato},pdfdisplaydoctitle=true,bookmarksopen=false]{hyperref}
\titleformat{\section}{\large\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\normalsize\bfseries\color{accent}}{}{0pt}{}
\titlespacing*{\section}{0pt}{15pt plus 3pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{11pt plus 2pt minus 1pt}{4pt}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Sharp Uniform Bounds from Relative Entropy\\[3pt]under Regularity Constraints\par}
\medskip
{\large\itshape Exact Lipschitz envelopes, analytic asymptotics,\\ and applications to Abel coordinates\par}
\medskip
{\large Etsuo Kato\par}
\smallskip
{\small \href{https://orcid.org/0009-0009-4172-0817}{ORCID 0009-0009-4172-0817}\quad\textbullet\quad 4 January 2027\par}
\end{center}

\Needspace{5\baselineskip}
\section{Abstract}

Let $w$ be a positive real analytic probability density on the circle of circumference one. Given the relative entropy $\delta=-\int\log w$ of the uniform law with respect to $w$, how large can $\|w-1\|_\infty$ be? For a fixed Lipschitz bound $K$ we determine the supremum at every attainable loss. Analytic approximations to centered tents preserve the prescribed loss and approach the supremum, which is unattained at positive loss. The attainable losses are bounded precisely when $K\le4$. Uniformly over $K>0$ and $K\delta\le s$, the least coefficient in $\|w-1\|_\infty^3\le C(s)K\delta$ is $r_s^3/s$, where $2\int_0^{r_s}(x-\log(1+x))\,dx=s$. For fixed $K$ the small-loss envelope is asymptotic to $(3K\delta)^{1/3}$. The inequality $\|w-1\|_\infty^3\le 3K\delta$ holds at every loss exactly when $K\le3$. At each fixed interior loss the sharp exponent for uniform stability up to translation is $1/3$, and we determine the optimal asymptotic constant. As $\delta\downarrow0$ at fixed $K$, the stability upper bound with this optimal asymptotic constant holds uniformly when the ratio of the deviation gap to $(3K\delta)^{2/3}$ stays below $1/3$ by a fixed margin. We identify the precise threshold at which negative troughs can intervene. Under a fixed modulus bound greater than one on a complex strip of half-width $\sigma$, the small-loss envelope is asymptotic to $\sqrt{\delta\log(1/\delta)/(\pi\sigma)}$. We show that the supremum of the relative error of Hessian metrics associated with analytic Abel coordinates equals the corresponding density supremum.

\textbf{\color{ink}Keywords} — relative entropy, uniform approximation, Lipschitz density, extremal problem, quantitative stability, analytic strip, Abel coordinate.

\Needspace{5\baselineskip}
\section{1. Introduction}

An average log loss can be small even when a density has a large peak. For example, give a smooth narrow peak mass $\varepsilon$ and mix it with a uniform background of mass $1-\varepsilon$. The loss from the uniform law is at most $-\log(1-\varepsilon)$, independently of the height of the peak. Periodized Gaussians give real analytic examples. A quantitative restriction on how quickly the density can change is therefore essential.

Two formulations lead to different sharp bounds. In the first we know a slope bound $K$ and a loss $\delta$ separately. In the second we know only a bound $s$ on their product and seek one coefficient valid for all $K$. For the first problem the answer is a family of centered tents whose flat part compensates for the mass of the peak. For the second the sharp coefficient is approached as the slope tends to infinity. A third setting replaces the slope bound by a uniform bound on a fixed complex strip. Its small-loss rate involves a logarithm.

Theorem~3.1 determines the first envelope. Section~4 identifies its full domain. Theorem~5.1 solves the second problem for every $s>0$. Section~6 explains why the threshold $K=3$ for the global cubic bound differs from the threshold $K=4$ for bounded losses. Theorem~6.2 quantifies convergence to the extremal tent. Proposition~6.4 gives the small-loss threshold for this estimate. Theorem~7.1 gives the strip asymptotics. Section~8 applies the results to the phase laws of Abel coordinates. All density estimates are proved directly on the circle.

\textbf{\color{ink}Earlier results and scope.} We use relative entropy in the sense of \cite{KL}, with the uniform law in the averaging position. In the Abel-coordinate problem, \cite[Section~4]{Phase} gives a cube-root bound under a Lipschitz hypothesis and leaves optimal estimates under a fixed strip norm untreated. Its sharp bounds for coordinate displacement concern cumulative probabilities. Comparing Hessians requires control of densities.

The limiting Lipschitz constant is related to a classical interpolation inequality. For a real mean-zero periodic Lipschitz function $f$, cut the period at a zero and extend by zero to the line. The extension is absolutely continuous, with derivative of compact support. Equation (1) of \cite[p.~64]{Nagy} with $\alpha=2$ gives $\|f\|_\infty^q\le(q/2)\|f\|_2^{2(p-1)/p}\|f'\|_p$ for $q=1+2(p-1)/p$. Sending $p$ to infinity gives $\|f\|_\infty^3\le(3/2)\|f'\|_\infty\|f\|_2^2$.

In the metric measure setting of \cite[arXiv v1]{BBKP}, Theorem~2 bounds the uniform norm using a modulus of continuity and integrals over balls. For a linear modulus the extremal function in their equation (7) is a truncated cone. Here the mean constraint requires centering the cone, and the logarithmic loss distinguishes its two orientations. A different entropy problem in \cite{LMZ} concerns $\int_{\mathbb R^N}|u|^2\log |u|^2$ at fixed $L^2$ norm. In \cite[Theorem~1.2]{LMZ} the logarithmic deficit controls the squared $L^2$ distance to the cone family up to translation, mass-preserving dilation and sign, with optimal exponent two. We also obtain a quadratic $L^2$ estimate as an intermediate step. Our stability problem asks for the uniform distance to translates at a prescribed loss.

The pointwise obstacles in Section~3 are related to density bands \cite{FZ}. The upper endpoint of the loss range is related to spherical rearrangement \cite{Nak} and convex order \cite{Ans}. Section~7 uses the classical Fourier decay estimate \cite{TW} and compares a second proof with \cite{BBKS}. We also discuss the relation to optimal recovery on a strip \cite{OW}. The questions addressed here include which sign of deviation is cheaper, how to keep the loss exact under analytic approximation, and which coefficient works uniformly over slope bounds. We determine the exact envelope at prescribed loss, the sharp coefficient for each product budget and the threshold $K=3$ for the global cubic bound. We also determine the exponent and asymptotic constant for stability up to translation, identify the small-loss threshold for negative troughs and prove matching strip asymptotics. We do not claim priority for the classical inequalities used in the proofs.

\Needspace{5\baselineskip}
\section{2. Densities, loss and deviation}

Write $\mathbb T=\mathbb R/\mathbb Z$ with circular distance $d$ and normalized length $du$. Unless specified otherwise, integrals and norms are on $\mathbb T$. Let $w$ be strictly positive, real analytic, periodic of period one and of mean one. With natural logarithms set
\[
f=w-1,\qquad M=M(w)=\|f\|_\infty,\qquad
\delta=\delta(w)=D(du\Vert w\,du)=-\int\log w.
\]

We use two classes. The class $\mathrm{Lip}_K$ requires $|w(u)-w(v)|\le Kd(u,v)$, where $K>0$ is an upper bound. The class $\mathcal A_{\sigma,B}$ requires a holomorphic extension satisfying $|w(z)|\le B$ on $|\operatorname{Im}z|<\sigma$, for $\sigma>0$ and $B>1$. For either class define
\[
E_{\mathcal W}(\delta)=\sup\{M(w):w\in\mathcal W,\ \delta(w)=\delta\}
\]
only at attainable losses. Write $E_K$ and $E_{\sigma,B}$ for the respective envelopes. Each domain is an interval containing zero because $1+t(w-1)$ stays in the class for $0\le t\le1$ and its loss varies continuously. Jensen's inequality gives $\delta\ge0$ with equality only at $w=1$.

Put $g(x)=x-\log(1+x)$ for $x>-1$. Then $\delta=\int g(f)$. Integrating $g'(x)=x/(1+x)$ gives $g(x)\ge x^2/(2\max(1,1+x))$. In particular,
\begin{equation}
\|f\|_2^2\le 2(1+M)\delta,\qquad
\delta=\tfrac12\|f\|_2^2(1+O(M))\quad(M\to0).
\tag{2.1}\label{eq:2.1}
\end{equation}

The expansion is uniform since the integrated cubic remainder is bounded by a constant times $M\|f\|_2^2$ for $M\le1/2$.

\Needspace{5\baselineskip}
\section{3. The exact Lipschitz envelope}

The comparison profiles in this section need only be Lipschitz. Analyticity is imposed on the densities over which the supremum is taken. For $a\ge0$ define the centered tent
\[
t_a(u)=(a-Kd(u,0))_+-a^2/K,\qquad w_a=1+t_a.
\]

For $a<K/2$ the positive part before centering has integral $a^2/K$. For $a<\sqrt K$ the flat height of $w_a$ is positive. These restrictions account for the two endpoints in the next theorem.

\Needspace{5\baselineskip}
\textbf{\color{ink}Theorem~3.1 (fixed slope bound).} Fix $K>0$. Put $a_*=\min(K/2,\sqrt K)$. For $0\le a<a_*$ define
\[
c=1-a^2/K,\qquad M_a=a-a^2/K,\qquad F(x)=x\log x-x,
\]
\[
\delta_a=-\left(1-\frac{2a}{K}\right)\log c
-\frac{2}{K}\big(F(c+a)-F(c)\big).
\]

Then $a\mapsto\delta_a$ is strictly increasing and
\begin{equation}
E_K(\delta_a)=M_a.
\tag{3.1}\label{eq:3.1}
\end{equation}

Every attainable loss occurs for exactly one such parameter $a$, as proved in Section~4. For $\delta_a>0$ no member of $\mathrm{Lip}_K$ attains the supremum. If one allows positive Lipschitz densities without the analyticity condition, the only maximizers at these losses are translates of $w_a$.

\textbf{\color{ink}Proof.} The profile $w_a=1+t_a=c+(a-Kd(u,0))_+$ has mean one, maximum $1+M_a$ and minimum $c$. Direct integration gives its loss $\delta_a$. The derivative of the loss can be computed by differentiating the integral on the sloping and flat parts separately. The moving boundary terms cancel because the two pieces agree there. Both $M_a$ and $\delta_a$ increase strictly on this interval. Indeed for $a>0$,
\[
\delta_a'=\frac{2}{K}\left(1-\frac{2a}{K}\right)
\left(\frac ac-\log(1+a/c)\right)>0.
\]

\emph{Range of deviations.} Let $M=\|w-1\|_\infty>0$. Measuring distance from an absolute extremum of $w-1$, integrate $\pm(w-1)\ge M-Kd$ with the appropriate sign. The identity $\int d(u,0)\,du=1/4$ gives $M\le K/4$. Equality would force a nonsmooth cone, so $M<K/4$ in the analytic class. For $K>4$ a negative deviation is less than $1<\sqrt K-1$. At a positive peak, $w\ge(1+M-Kd)_+$. If $1+M\ge K/2$, the integral of this lower bound is at least $K/4>1$, which is impossible. Otherwise its integral is $(1+M)^2/K<1$ by strict positivity off the cone. Thus $M<\sqrt K-1$ for $K>4$. In the analytic class there is therefore a unique $0<a<a_*$ with $M=M_a$, namely $a=(K/2)(1-\sqrt{1-4M/K})$.

\emph{Minimum loss for a prescribed deviation.} Translate the extremum to zero. For a positive peak compare $w$ with $v=1+t_a$ and set $\beta=c$. For a negative trough take $v=1-t_a$ and $\beta=1+a^2/K$. The latter profile is positive because $M<1$ in this case. Convexity and equality of the means give
\[
-\int\log w+\int\log v
\ge-\int(w-v)(1/v-1/\beta)\ge0.
\]

Indeed, on the sloping part of the positive profile $w\ge v>\beta$, and on that of the negative profile $w\le v<\beta$. Elsewhere $v=\beta$. The first inequality is strict for analytic $w$, since equality would require $w=v$.

This minimization has the same form as the single-density case of the density-band rule of Fauß and Zoubir \cite[arXiv v3, Corollary~1]{FZ}. The prescribed extremum and the slope bound impose a pointwise lower or upper obstacle. Clipping a constant at that obstacle gives the appropriate $v$, which itself respects the slope bound. The argument above verifies optimality directly. The comparison between the two signs is a separate step.

\emph{Comparing the signs.} Suppose $M=M_a<1$. Write $h=a^2/K$, so $0<h<M_a$. With normalized length on the circle let $\Delta(x)=|\{t_a>x\}|-|\{t_a<-x\}|$. For $0<x<h$ the positive tail has length $2(M_a-x)/K$. The negative tail includes both the flat part and two sloping pieces, giving length $1-2a/K+2(h-x)/K=1-2(M_a+x)/K$. Thus, away from the jump at $h$,
\[
\Delta(x)=
\begin{cases}
4M_a/K-1=-(1-2a/K)^2,&0<x<h,\\
2(M_a-x)/K,&h<x<M_a.
\end{cases}
\]

The mean-zero condition gives $\int_0^{M_a}\Delta(x)\,dx=0$. For $J(y)=\log((1+y)/(1-y))$, oddness and integration of its derivative give
\[
\int_0^1 J(t_a(u))\,du
=\int_0^{M_a}\big(J'(x)-J'(h)\big)\Delta(x)\,dx>0.
\]

Indeed $J'(x)=2/(1-x^2)$ is bounded and strictly increasing on $[0,M_a]$, and the two factors change sign together. The left side is the loss of $1-t_a$ minus that of $1+t_a$. Thus the positive peak costs strictly less than the negative trough. For $M_a\ge1$ a negative trough of that depth is impossible. In either case every analytic candidate with deviation $M_a>0$ has loss strictly greater than $\delta_a$.

For the larger Lipschitz class the only additional case to consider in this range argument is equality in the bound $M\le K/4$. The possible endpoint $M=K/4$ for $K<4$ forces a full triangular profile, with either orientation giving the same law. Its loss is the limit of $\delta_a$ at $a=K/2$ and is strictly larger than any loss in \eqref{eq:3.1}. For $K\ge4$ equality would force $w=1\pm(K/4-Kd(u,0))$ after translation. Either orientation has minimum $1-K/4\le0$.

\emph{Sharpness at exact loss.} Fix $a$ in the open parameter interval and choose $a_-<a<a_+$ there. Convolve $w_{a'}$, $a_-\le a'\le a_+$, with the periodization of a centered Gaussian of standard deviation $\varepsilon$. The Fourier multipliers $e^{-2\pi^2\varepsilon^2 k^2}$ give analytic profiles. These profiles have mean one, Lipschitz constant at most $K$ and a common positive lower bound. The uniform approximation error is at most $K\varepsilon\mathbb E|Z|$ for a standard normal $Z$, by averaging the Lipschitz estimate over the random shift. Hence the endpoint losses straddle $\delta_a$ for sufficiently small $\varepsilon$. Continuity in $a'$ gives a smoothed profile of loss exactly $\delta_a$. Shrinking the bracket to $a$ and taking widths tending to zero gives deviations tending to $M_a$. The preceding strict loss comparison and monotonicity exclude any deviation at least $M_a$ at that loss. At zero loss $w=1$. $\square$

\Needspace{5\baselineskip}
\section{4. Which losses are attainable?}

\Needspace{5\baselineskip}
\textbf{\color{ink}Theorem~4.1.} For $K>4$ the domain of $E_K$ is $[0,\infty)$. For $0<K\le4$ it is $[0,\delta_*)$, where
\[
\delta_*=-\int_0^1\log\big(1+(K/2)(u-1/2)\big)\,du.
\]

In particular $\delta_*=1-\log 2$ at $K=4$. In both regimes the range of $a\mapsto\delta_a$ in Theorem~3.1 is the full domain.

\textbf{\color{ink}Proof.} As $a\uparrow a_*$ the formula for $\delta_a$ tends to infinity for $K>4$ and to $\delta_*$ otherwise. At $K=4$ use $F(0)=0$ by continuity and $(1-2a/K)\log c\to0$. Theorem~3.1 realizes all the intermediate losses. To exclude larger losses for $K\le4$, let $Q$ be the increasing quantile function of $w$ at a uniform point of the circle. For nonconstant analytic $w$ the distribution has no atoms. Between any two levels $x<y$ in its range, each of the two arcs from a minimum to a maximum spends length at least $(y-x)/K$ between those levels, by the Lipschitz bound. The probability of the interval between those levels is therefore at least $2(y-x)/K$. Inverting the continuous strictly increasing distribution function on its support shows that $Q$ is $K/2$-Lipschitz.

Write $U(u)=1+(K/2)(u-1/2)$. Then $Q-U$ is continuous and nonincreasing with mean zero, so it vanishes at an interior point. At a crossing value $z=Q(u_*)=U(u_*)$ in the interior, subtract the tangent at $z$ from $-\log$. The remainder decreases below $z$ and increases above it. On either side of $u_*$, $Q$ lies between $U$ and $z$, so integration gives $-\int\log Q\le-\int\log U$. The endpoint singularity at $K=4$ is integrable. Equality would force $Q=U$, impossible since $M<K/4$. For $w\equiv1$ the loss is zero. This proves the stated range. $\square$

\textbf{\color{ink}Relation to rearrangement and convex order.} On the unit-circumference circle the distance from a fixed point is uniform on $[0,1/2]$. The two-arc argument above gives a one-dimensional realization of the spherical domination principle of Gromov as presented in \cite[arXiv v2, Theorem~1.1]{Nak}. After rescaling, the comparison of $Q$ with $U$ is the mean-$1/2$ case of \cite[Lemma~4.1]{Ans}. Indeed $1/2+2(Q-1)/K$ takes values in $[0,1]$, has mean $1/2$ and is 1-Lipschitz. The comparison law in that lemma is uniform, which gives the law of $U$ upon undoing the rescaling. At $K=4$ the direct argument above also handles the logarithm at the endpoint. These comparisons concern the largest possible loss. The fixed-deviation minimum and the recovery of the supremum within the analytic class require the preceding steps.

\Needspace{5\baselineskip}
\section{5. The best coefficient for every product bound}

A single number $s$ may be available in place of separate values of $K$ and $\delta$. Define
\[
H(y)=\int_0^y g(x)\,dx
=\frac{y^2}{2}+y-(1+y)\log(1+y),\qquad y\ge0.
\]

Since $H$ increases strictly from zero to infinity, $2H(r_s)=s$ determines one $r_s>0$ for each $s>0$.

\Needspace{5\baselineskip}
\textbf{\color{ink}Theorem~5.1 (uniform coefficient).} For every $s>0$,
\begin{equation}
\sup_{\substack{K>0,\ w\in\mathrm{Lip}_K\\0<K\delta(w)\le s}}
\frac{M(w)^3}{K\delta(w)}
=\sup_{\substack{K>0,\ w\in\mathrm{Lip}_K\\K\delta(w)=s}}
\frac{M(w)^3}{s}
=C(s):=\frac{r_s^3}{s}.
\tag{5.1}\label{eq:5.1}
\end{equation}

Both suprema range over pairs $(K,w)$. Neither supremum is attained. Equivalently, the largest possible deviation in the sense of a supremum is $r_s$ both at product $s$ and under the budget $K\delta\le s$.

\textbf{\color{ink}Proof.} Take $u_0$ with $|f(u_0)|=M$. As $f$ has a zero, $M\le K/2$. The slope bound yields $|f(u)|\ge(M-Kd(u,u_0))_+$. Since $g$ is increasing on $[0,\infty)$ and $g(-x)>g(x)$ for $0<x<1$, integrating on both sides of $u_0$ gives
\begin{equation}
K\delta=K\int g(f)\ge K\int g(|f|)\ge2H(M).
\tag{5.2}\label{eq:5.2}
\end{equation}

The first inequality in \eqref{eq:5.2} is strict at positive loss because $f$ must then be negative on an open set. Thus $M<r_s$ at positive loss under the budget. Integrating $g'(x)=x/(1+x)$ gives
\[
\frac{H(y)}{y^3}=\int_0^1\frac{(1-u)u}{1+yu}\,du,\qquad y>0.
\]

The right side decreases strictly. Hence $M^3/(K\delta)<M^3/(2H(M))<r_s^3/(2H(r_s))=C(s)$.

For sharpness fix $s>0$. For each $K>4$, Theorems~3.1 and 4.1 give a unique $a_K$ with $K\delta_{a_K}=s$. For fixed $a>0$ and all sufficiently large $K$, integration on the flat part and the slopes gives
\[
K\delta_a=(K-2a)g(-a^2/K)+2\int_0^a g(x-a^2/K)\,dx
\longrightarrow 2H(a).
\]

The first term is $O_a(K^{-1})$ and the integrand converges uniformly. For $0<\varepsilon<r_s$ apply this limit at $r_s-\varepsilon$ and $r_s+\varepsilon$. Strict monotonicity in $a$ brackets $a_K$ between these values for sufficiently large $K$. Thus $a_K\to r_s$ and $M_{a_K}\to r_s$. For each such $K$, Theorem~3.1 gives analytic densities at loss exactly $s/K$ with deviation within $1/K$ of $M_{a_K}$. Their ratios tend to $r_s^3/s$. This also proves the assertion for the deviation itself. $\square$

\Needspace{5\baselineskip}
\textbf{\color{ink}Corollary~5.2.} The coefficient $C(s)$ is strictly increasing, with $C(s)\to3$ as $s\downarrow0$ and $C(s)\sim\sqrt{s}$ as $s\to\infty$.

\textbf{\color{ink}Proof.} Use the strict decrease of $H(y)/y^3$ and the equivalents $2H(y)\sim y^3/3$ at zero and $2H(y)\sim y^2$ at infinity. $\square$

For orientation, the following rounded values come from bisection of $2H(r)=s$. The formula in \eqref{eq:5.1} defines the constants.

\begin{center}
\begin{tabular}{r@{\qquad}r@{\qquad}r}\toprule
 $s$ & $r_s$ & $C(s)$ \\
\midrule
 $0.01$ & 0.326349 & 3.475726 \\
 $1/6$ & 0.891629 & 4.253088 \\
 $1$ & 1.750883 & 5.367495 \\
 $10$ & 4.409771 & 8.575278 \\
\bottomrule\end{tabular}
\end{center}

\Needspace{5\baselineskip}
\section{6. The cubic bound and stability up to translation}

\Needspace{5\baselineskip}
\textbf{\color{ink}Proposition~6.1.} For each fixed $K>0$,
\[
E_K(\delta)\sim(3K\delta)^{1/3}\qquad(\delta\downarrow0).
\]

For $0<K\le3$ the strict bound $E_K(\delta)^3<3K\delta$ holds at every attainable positive loss. For $K>3$ there are analytic densities violating $M^3\le3K\delta$ at every sufficiently small positive loss. Thus the local and global bounds have the same threshold.

\textbf{\color{ink}Proof.} Since $\int t_a^2=2a^3/(3K)-a^4/K^2$, \eqref{eq:2.1} applied to $1+t_a$ gives $\delta_a\sim a^3/(3K)$. The exact formula \eqref{eq:3.1} and $M_a\sim a$ give the equivalent. To decide the inequality itself we need further terms.

For fixed $K>0$ and small $a>0$, the uncentered tent has $j$th moment $2a^{j+1}/((j+1)K)$ for integers $j\ge1$. Thus $\int t_a^3=a^4/(2K)+O_K(a^5)$ and $\int t_a^4=O_K(a^5)$. Using the exact second moment and Taylor expansion gives
\[
\delta_a=\frac{a^3}{3K}-\frac{a^4}{2K^2}-\frac{a^4}{6K}+O_K(a^5),
\qquad
M_a^3-3K\delta_a=\frac{K-3}{2K}a^4+O_K(a^5).
\]

When $K>3$ the leading difference is positive. The exact-loss approximation in Theorem~3.1 therefore supplies analytic violations.

Now suppose $0<K\le3$. For $0<a<K/2$ put $t=a/K$, $c=1-Kt^2$ and $y=a/c$. Differentiation gives
\[
\frac{d}{da}(3K\delta_a-M_a^3)
=3(1-2t)\big(2g(y)-a^2(1-t)^2\big).
\]

Since $2u\,du$ is a probability measure on $[0,1]$ with mean $2/3$, Jensen's inequality gives
\[
2g(y)=y^2\int_0^1\frac{2u}{1+yu}\,du
\ge\frac{y^2}{1+2y/3}=\frac{a^2}{c(c+2a/3)}.
\]

Using $0<c<1$, $2t/3-t^2>0$ and $K\le3$, we obtain
\[
c(c+2a/3)\le 1+K(2t/3-t^2)\le(1-t)(1+3t).
\]

The four numbers $1-t,1-t,1-t,1+3t$ have arithmetic mean one and are unequal. Hence $(1-t)^3(1+3t)<1$. The derivative is positive, and the difference vanishes at zero. Theorems~3.1 and 4.1 give the assertion throughout the domain. $\square$

\Needspace{5\baselineskip}
\textbf{\color{ink}Theorem~6.2 (sharp stability at fixed loss).} Fix $K>0$, $0<a_0<a_*$ and $\delta_0=\delta_{a_0}$. For $w\in\mathrm{Lip}_K$ with $\delta(w)=\delta_0$ set
\[
\eta(w)=M_{a_0}-M(w),\qquad
\rho(w)=\min_{\tau\in\mathbb T}\|w-w_{a_0}(\cdot-\tau)\|_\infty.
\]

By Theorem~3.1, $\eta(w)>0$. There is a finite $C_{K,a_0}$ such that $\rho(w)\le C_{K,a_0}\eta(w)^{1/3}$ for every such $w$. More precisely, with $c=1-a_0^2/K$,
\begin{equation}
\limsup_{\substack{w\in\mathrm{Lip}_K,\ \delta(w)=\delta_0\\ \eta(w)\to0}}
\frac{\rho(w)}{\eta(w)^{1/3}}
=\big(6c^2g(a_0/c)\big)^{1/3}.
\tag{6.1}\label{eq:6.1}
\end{equation}

The constant in \eqref{eq:6.1} concerns vanishing gaps. We do not assert that it works for all gaps.

\textbf{\color{ink}Proof.} \emph{A preliminary bound.} Write $\eta=\eta(w)$ and choose $b<a_0$ with $M_b=M(w)$. Since $M'_{a_0}>0$, we have $a_0-b=O(\eta)$ and $\delta_0-\delta_b=O(\eta)$. An absolute extremum cannot be a negative trough for arbitrarily small gaps. Indeed, such a sequence would have $M_b<1$ and $\delta_0\ge\delta(1-t_b)$ by Section~3. If $M_{a_0}<1$, continuity and the strict sign comparison contradict this. If $M_{a_0}=1$, the difference $\delta(1-t_b)-\delta_b$ is still bounded away from zero. In the signed-tail integral of Section~3 restrict to a closed interval of positive length inside $(a_0^2/K,1)$. The integrand there converges uniformly to a strictly positive function and is nonnegative elsewhere. If $M_{a_0}>1$, eventually $M_b>1$.

Translate a positive peak to zero. On the range of $w,w_b$ the second derivative of $-\log x$ is at least $(1+M_b)^{-2}$. Retaining the quadratic remainder in the obstacle comparison gives
\[
\delta_0-\delta_b\ge\frac{\|w-w_b\|_2^2}{2(1+M_b)^2}.
\]

The difference has mean zero and Lipschitz constant at most $2K$. Integrating the square of the cone of slope $2K$ below its absolute value at a maximum gives $\|w-w_b\|_\infty^3\le3K\|w-w_b\|_2^2$ (the difference has a zero, so the cone fits). Since $\|w_b-w_{a_0}\|_\infty=O(\eta)$, the upper estimate follows.

For gaps bounded away from zero the same estimate follows after increasing the constant, since $\rho(w)\le M(w)+M_{a_0}\le K/2$.

\emph{Reduction to a local loss estimate.} Keep the peak at zero. Put $v=w_b$, $c_b=1-b^2/K$ and
\[
\xi_b=\min_{\tau\in\mathbb T}\|w-v(\cdot-\tau)\|_\infty,\qquad
\mathcal E=\delta_0-\delta_b.
\]

The minimum exists by continuity and is positive since $v$ has corners. We have $\xi_b\to0$, $|\rho(w)-\xi_b|=O(\eta)$ and
\[
\frac{\mathcal E}{\eta}\longrightarrow
\frac{\delta'_{a_0}}{M'_{a_0}}=\frac2K g(a_0/c).
\]

Lemma~6.3 below applies for all sufficiently small gaps because $b\to a_0\in(0,a_*)$ and $\xi_b\to0$. Its estimate \eqref{eq:6.2} gives
\[
\xi_b^3\le3Kc_b(c_b+\xi_b)\mathcal E
=(1+o(1))6c^2g(a_0/c)\eta.
\]

The error is uniform over $w$ at fixed $K,a_0$ as $\eta\to0$. Since $\eta=o(\eta^{1/3})$, the same upper bound holds for $\rho(w)^3$.

\emph{Sharpness with one downward tent.} Choose a point $u_0$ inside the flat arc of $w_{a_0}$ and a nonnegative Lipschitz function $\psi$ of integral one supported on a closed subarc of its interior away from $u_0$. For $b$ near $a_0$ and small $h>0$ set
\[
V_{b,h}(u)=w_b(u)-(h-Kd(u,u_0))_++\frac{h^2}{K}\psi(u).
\]

The two perturbations have disjoint supports inside the common flat arc and their integrals cancel. The slope bound holds since $h^2\operatorname{Lip}(\psi)/K\le K$ for small $h$. Positivity and $M(V_{b,h})=M_b$ follow from $c>0$ and $a_0^2/K<M_{a_0}$. Equal means allow us to replace $-\log x$ by $G_b(x)=-\log x+x/c_b$ in the loss difference. Taylor expansion at its minimum $c_b$ gives a cost of $O(h^4)$ for the compensation. The downward tent has squared $L^2$ norm $2h^3/(3K)$. Hence uniformly in $b$,
\[
\delta(V_{b,h})-\delta_b=\frac{h^3}{3Kc_b^2}+O(h^4).
\]

Set $L=1/(3Kc^2\delta'_{a_0})$. At $b=a_0-\lambda h^3$ the excess over $\delta_0$ is $(L-\lambda)\delta'_{a_0}h^3+o(h^3)$ uniformly for $L/2\le\lambda\le2L$. Convolve with the periodic Gaussian of Section~3 of width $h^4$. Both the uniform error and the loss error are $O(h^4)$ by the slope bound and common positive lower bound. The endpoint signs persist. Continuity gives a smoothed $W_h\in\mathrm{Lip}_K$ of loss exactly $\delta_0$, necessarily with $\lambda=L+o(1)$. Thus
\[
\eta(W_h)=M'_{a_0}Lh^3+o(h^3)
=\frac{h^3}{6c^2g(a_0/c)}+o(h^3).
\]

Every translated target tent is at least $c$, while $W_h(u_0)=c-h+O(h^3)$. The unshifted comparison gives the reverse estimate $\rho(W_h)\le h+O(h^3)$ by disjointness of the supports and $\|w_b-w_{a_0}\|_\infty=O(h^3)$. This proves \eqref{eq:6.1}. $\square$

\Needspace{5\baselineskip}
\textbf{\color{ink}Lemma~6.3 (local loss bound up to translation).} Let $0<b<a_*$, $v=w_b$, $c_b=1-b^2/K$, and let $w$ be a positive $K$-Lipschitz density of mean one with $w(0)=\max w=1+M_b$. Write $\xi=\min_\tau\|w-v(\cdot-\tau)\|_\infty$. If $\xi\le b$ and $3\xi\le K/2-b$, then
\begin{equation}
\mathcal E:=\delta(w)-\delta_b\ge
\frac{\xi^3}{3Kc_b(c_b+\xi)}.
\tag{6.2}\label{eq:6.2}
\end{equation}

\textbf{\color{ink}Proof.} The case $\xi=0$ follows by translation invariance. Suppose $\xi>0$. Write $G_b(x)=-\log x+x/c_b$. Equal means give $\mathcal E=\int(G_b(w)-G_b(v))$. The integrand is nonnegative pointwise. On the slopes $w\ge v\ge c_b$ by the peak constraint, and on the flat arc $v=c_b$ minimizes $G_b$.

\emph{Discrepancies on the flat arc.} If $w\le c_b-\xi$ somewhere, that point lies on the flat arc at distance at least $\xi/K$ from both ends by the slope bound. The slope bound forces a downward tent of depth $\xi$. For $0\le x\le\xi$ and $c_b\pm x>0$ we have
\[
G_b(c_b\pm x)-G_b(c_b)
=\int_0^x\frac{y}{c_b(c_b\pm y)}\,dy
\ge\frac{x^2}{2c_b(c_b+\xi)}.
\]

In the downward case $\xi<c_b$ by positivity, so integration gives
\[
\mathcal E\ge \frac{2}{K}\int_0^\xi
\big(G_b(c_b-x)-G_b(c_b)\big)\,dx
\ge\frac{\xi^3}{3Kc_b(c_b+\xi)}.
\]

The same argument with $c_b+x$ applies if $w\ge c_b+\xi$ at a flat point at distance at least $\xi/K$ from both ends. Both cases already give \eqref{eq:6.2}, so we exclude them below.

\emph{Moving the comparison tent.} For $-1<t<1$ put $v_t(u)=v(u-t\xi/K)$. By minimality of $\xi$ there is a point where $|w-v_t|\ge \xi$. In fact only $w-v_t\ge \xi$ is possible. On the original slopes use $w\ge v$ and $\|v_t-v\|_\infty\le |t|\xi$. Everywhere $w\ge 1+M_b-Kd(u,0)$, so the same lower bound $w-v_t\ge-|t|\xi$ holds wherever $v_t>c_b$. Elsewhere use $w>c_b-\xi$.

Split the circle into the closed right and left semicircles from zero to its antipode, indexed by $s=+1,-1$. On side $s$ use the outward coordinate $x=(Kd(u,0)-b)/\xi$, so the end of the original slope is at $x=0$. At any point with $w-v_t\ge \xi$, write $H=(w-c_b)/\xi$. Then
\begin{equation}
x<1,\qquad H\ge1,\qquad x+H\ge1+st.
\tag{6.3}\label{eq:6.3}
\end{equation}

Indeed the first inequality follows from the excluded flat cases because a point with $x\ge1$ is at least $\xi/K$ from each end of the flat arc by $K/2-b\ge3\xi$. For the last two use $v_t\ge c_b+\xi(st-x)_+$ there. This follows from the translated cone formula unless the point lies between the two peaks. On that segment $v_t\ge1+M_b-|t|\xi$ because $\xi\le b$. Since $w\le1+M_b$, we get $w-v_t\le|t|\xi<\xi$.

\emph{Loss on one side.} Denote the integral of $G_b(w)-G_b(v)$ on side $s$ by $\mathcal E_s$. If \eqref{eq:6.3} holds at a discrepancy point on that side, then
\begin{equation}
\begin{aligned}
\mathcal E_s&\ge \frac{\xi^3}{2Kc_b(c_b+\xi)} F_0(1+st),\\
F_0(A)&=\int_0^1 2z\min\{A,2(1-z)\}\,dz\\
&=\frac23-\frac{(2-A)^3}{12}\quad(0\le A\le2).
\end{aligned}
\tag{6.4}\label{eq:6.4}
\end{equation}

To see this, fix $0<z<1$. In the same outward coordinate, the points $y$ where $v\le c_b+\xi z$ and $w\ge c_b+\xi z$ include the intersection
\[
[-z,\infty)\ \cap\ [x-H+z,x+H-z]
\]
within the semicircle, by the slope bound. Before restriction its length is $\min\{x+H,2(H-z)\}$, at least $\min\{1+st,2(1-z)\}$. The left endpoint is between $-1$ and $1$ since $x<1$ and $H\ge1$. The required length is at most two, and the coordinate range $[-b/\xi,(K/2-b)/\xi]$ contains $[-1,3]$ by hypothesis. Thus restriction preserves the lower bound. Integrate these lengths with the spatial factor $\xi/K$ and the level weight
\[
\xi G_b'(c_b+\xi z)=\frac{\xi^2z}{c_b(c_b+\xi z)}.
\]

This counts only positive levels between $v$ and $w$, so it gives a lower bound by nonnegativity. The weight is at least $\xi^2z/[c_b(c_b+\xi)]$, proving \eqref{eq:6.4} uniformly in $t$.

\emph{Combining the two sides.} The sets of $t\in(-1,1)$ for which the right or left semicircle contains a discrepancy $w-v_t\ge \xi$ are relatively closed by continuity of the respective maxima. They cover the interval. If either covers it alone, send $t\to s$ in \eqref{eq:6.4} for that side and use $F_0(2)=2/3$. Otherwise connectedness gives a common $t$. Adding the two bounds is legitimate since the semicircles overlap only at their endpoints, and
\[
F_0(1+t)+F_0(1-t)=\frac76-\frac{t^2}{2}\ge\frac23.
\]

This proves \eqref{eq:6.2}. $\square$

\Needspace{5\baselineskip}
\textbf{\color{ink}Proposition~6.4 (the small-loss threshold).} Fix $K>0$. In the notation of Theorem~6.2 put $a=a_0$, $\delta_0=\delta_a$, $c=1-a^2/K$ and let $a\downarrow0$. For sufficiently small $a$ there is a unique $b_-\in(0,a)$ such that $\delta(1-t_{b_-})=\delta_a$. The threshold $\eta_-$ has the expansion
\begin{equation}
\eta_-:=M_a-M_{b_-},\qquad
\frac{\eta_-}{(3K\delta_a)^{2/3}}
=\frac13-\frac{a}{K}+O_K(a^2).
\tag{6.5}\label{eq:6.5}
\end{equation}

For all $w\in\mathrm{Lip}_K$ of loss $\delta_a$ with $\eta=\eta(w)\le\eta_-$, uniformly,
\begin{equation}
\rho(w)\le(1+o(1))\big(6c^2g(a/c)\eta\big)^{1/3}
=(1+o(1))(3a^2\eta)^{1/3}.
\tag{6.6}\label{eq:6.6}
\end{equation}

In particular this holds if $\eta\le(1/3-\theta)(3K\delta_a)^{2/3}$ for any fixed $0<\theta<1/3$. For each small $a$, $\eta_-$ is the infimum of gaps of analytic candidates whose absolute deviation occurs at a negative trough. There are such candidates with $\eta/(3K\delta_a)^{2/3}<1/3$ tending to $1/3$ for which the ratio of $\rho(w)$ to $(3a^2\eta)^{1/3}$ tends to infinity.

\textbf{\color{ink}Proof.} \emph{The cost of changing sign.} Write $\Lambda_\pm(x)=\delta(1\pm t_x)$, taking the upper signs together and the lower signs together throughout. For small $x$ both branches are analytic from the right at zero by the integral formula
\[
\Lambda_\pm(x)=-(1-2x/K)\log(1\mp x^2/K)
-\frac2K\int_0^x\log(1\pm(y-x^2/K))\,dy.
\]

Expanding yields
\[
\Lambda_\pm(x)=\frac{x^3}{3K}
-\left(\frac1{2K^2}\pm\frac1{6K}\right)x^4
+\left(\frac1{10K}\pm\frac2{3K^2}\right)x^5+O_K(x^6).
\]

Indeed the third and fourth centered moments are $x^4/(2K)-2x^5/K^2+O_K(x^6)$ and $2x^5/(5K)+O_K(x^6)$, respectively, by the moment formula in Proposition~6.1. Both derivatives are asymptotic to $x^2/K$. Since $\Lambda_-(a)-\Lambda_+(a)\sim a^4/(3K)>0$, existence and uniqueness follow by monotonicity, and $b_-\sim a$. Substituting into $\Lambda_-(b_-)=\Lambda_+(a)$ gives
\[
b_-=a-\frac{a^2}{3}+\left(\frac19+\frac{2}{3K}\right)a^3+O_K(a^4).
\]

Indeed the displayed polynomial leaves a residual $O_K(a^6)$, and the derivative between it and $b_-$ is asymptotic to $a^2/K$. Now use $\eta_-=(a-b_-)(1-(a+b_-)/K)$ and $(3K\delta_a)^{2/3}=a^2[1-(1/K+1/3)a+O_K(a^2)]$ to obtain \eqref{eq:6.5}.

\emph{Uniform upper bound.} Write $M(w)=M_b$. For $\eta\le\eta_-$ we have $b_-\le b<a$. A negative absolute extremum would give $\delta_a>\Lambda_-(b)\ge \Lambda_-(b_-)=\delta_a$ by the strict analytic obstacle comparison in Section~3. Translate the positive peak to zero. Since $b=a+O_K(a^2)$, the derivative ratio from Theorem~3.1 gives uniformly
\[
\mathcal E=\delta_a-\delta_b=(1+o(1))a^2\eta/K.
\]

The preliminary quadratic and cone estimates in Theorem~6.2 give $\xi_b^3\le6K(1+M_b)^2\mathcal E=O_K(a^2\eta)=O_K(a^4)$. Thus $\xi_b=o(b)$, so both size conditions in Lemma~6.3 hold. Its conclusion gives $\xi_b^3\le(1+o(1))3a^2\eta$. Also
\[
|\rho(w)-\xi_b|\le\|w_a-w_b\|_\infty=O_K(\eta)
=o((a^2\eta)^{1/3})
\]
because $\eta/a=O_K(a)$. As $6c^2g(a/c)\sim3a^2$, this proves \eqref{eq:6.6}.

\emph{Analytic troughs at the threshold.} Fix a small $a$. Bracket $b_-$ by nearby parameters in $(0,a)$ and convolve the profiles $1-t_x$ with the periodic Gaussian of Section~3. Strict increase of $\Lambda_-$ preserves the bracketing of $\delta_a$ for sufficiently narrow kernels. Shrinking the bracket and kernel width gives analytic densities of exact loss $\delta_a$ converging uniformly to $1-t_{b_-}$. Their absolute extrema are negative deviations since $M_{b_-}>b_-^2/K$. This proves the infimum claim, with strict nonattainment by the obstacle comparison.

For each $a$ choose the uniform error below $a^4$. Then $0<\eta-\eta_-\le a^4$, so \eqref{eq:6.5} puts the normalized gap strictly below $1/3$ for small $a$. Every translated target tent is at least $c$, whereas the candidate takes a value at most $1-M_{b_-}+a^4$ at zero. Consequently $\rho(w)\ge M_{b_-}-a^2/K-a^4\sim a$, while $(3a^2\eta)^{1/3}\sim a^{4/3}$. This proves the claimed divergence. $\square$

\Needspace{5\baselineskip}
\section{7. A fixed analytic strip}

\Needspace{5\baselineskip}
\textbf{\color{ink}Theorem~7.1.} Fix $\sigma>0$ and $B>1$. In $\mathcal A_{\sigma,B}$ all sufficiently small positive losses occur and
\[
E_{\sigma,B}(\delta)\sim
\sqrt{\frac{\delta\log(1/\delta)}{\pi\sigma}}\qquad(\delta\downarrow0).
\]

The leading constant is independent of the fixed bound $B$. The finite-loss bound \eqref{eq:7.2} below retains its dependence on $B$.

\textbf{\color{ink}Proof.} Write $\widehat f(k)=\int_0^1 f(u)e^{-2\pi iku}\,du$. The extension is periodic by the identity theorem.

\emph{Strip upper bound.} For $k\ne0$, shift the Fourier integral for $w$ toward the lower edge for $k>0$ and the upper edge for $k<0$. Periodicity cancels the vertical integrals. Letting the shift approach the strip width gives $|\widehat f(k)|=|\widehat w(k)|\le Be^{-2\pi\sigma|k|}$. The zeroth coefficient of $f$ vanishes. For any integer $N\ge0$, Cauchy–Schwarz on the low frequencies and a geometric sum on the tail give
\begin{equation}
M\le\sqrt{2N}\|f\|_2+R_N,\qquad R_N=\frac{2Be^{-2\pi\sigma(N+1)}}{1-e^{-2\pi\sigma}}.
\tag{7.1}\label{eq:7.1}
\end{equation}

Combining \eqref{eq:7.1} with $\|f\|_2^2\le2(1+M)\delta$ and solving the quadratic when $M>R_N$ gives the following bound, also valid for $M\le R_N$,
\begin{equation}
M\le R_N+2N\delta+2\sqrt{N\delta(1+R_N+N\delta)}.
\tag{7.2}\label{eq:7.2}
\end{equation}

Taking $N=\lceil\log(1/\delta)/(4\pi\sigma)\rceil$ makes $R_N=O_{\sigma,B}(\sqrt \delta)$, so the last term alone contributes to the leading constant. It is asymptotic to $2\sqrt{N\delta}$, which gives the upper estimate.

\emph{Strip lower bound.} Now take $N=\lfloor\log(1/\delta)/(4\pi\sigma)\rfloor$ and set
\[
w_\varepsilon(u)=1+2\varepsilon\sum_{k=1}^N\cos(2\pi ku).
\]

For $0\le\varepsilon\le2\sqrt{\delta/N}$ the real deviation is at most $4\sqrt{N\delta}=o(1)$, hence positivity holds. On the strip the deviation is at most $2\varepsilon e^{2\pi\sigma N}/(1-e^{-2\pi\sigma})=O_\sigma(N^{-1/2})$, eventually below $B-1$. Orthogonality gives $\|w_\varepsilon-1\|_2^2=2N\varepsilon^2$. The loss varies continuously from zero to $(4+o(1))\delta$, so it equals $\delta$ for some $\varepsilon\sim\sqrt{\delta/N}$. At zero the deviation is $2N\varepsilon\sim2\sqrt{N\delta}$, as required. $\square$

\Needspace{5\baselineskip}
\subsection{7.1. A weighted Fourier estimate}

A second derivation checks the frequency count. Parseval on the lines $\operatorname{Im}u=\pm y$, averaged and followed by $y\uparrow\sigma$, gives $\sum_{k\ne0}\cosh(4\pi\sigma k)|\widehat f(k)|^2\le B^2-1$. For $0<t<1$ weighted Cauchy–Schwarz gives
\[
M^2\le\big(\|f\|_2^2+t(B^2-1)\big)
\sum_{k\ne0}\frac{1}{1+t\cosh(4\pi\sigma k)}.
\]

The sum is $\log(1/t)/(2\pi\sigma)+O_\sigma(1)$. Indeed, up to $|k|\le\log(1/t)/(4\pi\sigma)$ the deficits from one have bounded geometric sum, as do the terms beyond the cutoff. First take $t=\delta$ and use $\|f\|_2^2\le2B\delta$ to obtain $M=o(1)$. Then take $t=\delta/\log(1/\delta)$ and use the loss expansion. This gives $M^2\le(1+o(1))\delta\log(1/\delta)/(\pi\sigma)$ again.

\Needspace{5\baselineskip}
\subsection{7.2. Relation to interpolation and optimal recovery}

The strip coefficient estimate is \cite[equation (3.18)]{TW} after rescaling the period. To compare the weighted estimate with \cite[arXiv v2, Theorem~2]{BBKS}, set $b_k=\cosh(4\pi\sigma k)$ and use the mean-zero Hilbert space with squared norm $\sum_{k\ne0}b_k|\widehat f(k)|^2$. Point evaluation is bounded there because $\sum_{k\ne0}b_k^{-1}<\infty$. In the orthonormal basis $e^{2\pi iku}/\sqrt{b_k}$, the inclusion into $L^2$ and the Fourier multiplier $\sqrt{b_k}$ into $L^2$ map the $k$th basis vector to vectors of squared norms $1/b_k$ and $1$, respectively. With weights $(1,t)$ their contribution to the point-evaluation sum is $(1/b_k)/(1/b_k+t)=1/(1+tb_k)$. This identifies the diagonal specialization without assuming that point evaluation is bounded on ordinary $L^2$. The proof above uses weighted Cauchy–Schwarz directly.

Osipenko and Wilderotter \cite{OW} study uniform recovery of periodic analytic functions from finitely many observations under strip bounds. Here the information is a single prescribed integral loss. Once the upper bound gives $M=o(1)$, \eqref{eq:2.1} converts this constraint to $\|f\|_2^2\sim2\delta$. The lower construction adjusts the Fourier amplitude to meet the original loss exactly. For finite losses one can minimize the right side of \eqref{eq:7.2} over integers $N\ge0$, since the leading equivalent alone gives no error guarantee.

\Needspace{5\baselineskip}
\section{8. Application to Abel coordinates}

In the phase model of \cite{Phase}, each Abel coordinate determines a probability law on a fundamental interval through its derivative. Fix $b>e^{1/e}$ and a real analytic $A$ on $\mathbb R$ with $A'>0$, $A(1)=0$ and $A(b^x)=A(x)+1$. We assume such a calibration coordinate is given. Let $S$ range over coordinates satisfying the same conditions. Both equal $-1$ at zero, so $A'$ and $S'$ on $[0,1]$ define probability measures $\mu_A$ and $\mu_S$. Put $\mathcal L(S)=D(\mu_A\Vert\mu_S)$.

For an interior point $p$ of a probability simplex with $n\ge2$ sites, the potential $\Phi_S(p)=\sum_i\int_1^{p_i}S(x)\,dx$ induces the Hessian form $G_S(p)[v,v]=\sum_i S'(p_i)v_i^2$ on vectors with $\sum_i v_i=0$. Define $G_A$ analogously.

\Needspace{5\baselineskip}
\textbf{\color{ink}Proposition~8.1.} Write $S=\phi\circ A$ with $\phi(0)=0$ and $\phi(u+1)=\phi(u)+1$. This representation exists and is unique. For either class $\mathcal W$ of Section~2 and every attainable $\delta$, the supremum of
\[
\left|\frac{G_S(p)[v,v]}{G_A(p)[v,v]}-1\right|
\]
over $\phi'\in\mathcal W$, $\mathcal L(S)=\delta$, interior $p$ and nonzero tangent vectors $v$ is $E_{\mathcal W}(\delta)$. This is true for every fixed $A$ and $n$, even if $p$ is fixed at the uniform law.

\textbf{\color{ink}Proof.} Every real orbit meets $[0,1]$. A negative argument enters it in one forward step. Above one, logarithms to base $b$ strictly decrease while the argument exceeds one, and indefinite descent above one would give a fixed point, impossible since $b^x>x$ everywhere. On $[-1,0]$ put $\phi=S\circ A^{-1}$. The Abel equations identify the endpoint germs by unit translation. Thus $\phi$ extends uniquely and analytically by the displayed translation rule, and the orbit property gives $S=\phi\circ A$ globally. Its derivative $w=\phi'$ is positive, periodic and of mean one. Conversely, every such analytic density gives a coordinate by integrating $w$ from zero to define $\phi$.

The substitution $u=A(x)$ gives $\mathcal L(S)=-\int_{-1}^0\log w(u)\,du=\delta(w)$. The metric ratio is a weighted average of $w(A(p_i))$, with weights proportional to $A'(p_i)v_i^2$. Its deviation is at most $M(w)$. At $p_i=1/n$ and $v=e_1-e_2$ the ratio equals $w(A(1/n))$. Both density classes and the loss are invariant under translation. Translate $w$ to place an absolute extremum of $w-1$ at that phase, then integrate it with initial value zero. This realizes $M(w)$ at the uniform law for the translated candidate. Taking suprema proves the assertion. $\square$

For comparison, \cite[Section~4]{Phase} gives $(16K\mathcal L(S))^{1/3}$ when $K\mathcal L(S)\le1/16$ under the phase Lipschitz bound. Theorem~5.1 gives the best coefficient for any product budget, while Theorem~3.1 uses the two parameters separately. At the same budget $s=1/16$, solving $2H(r_s)=s$ gives $r_s\approx0.624194$ and $C(s)\approx3.891158$. The new cube-root bound is therefore about $62.4\%$ of the previous one. The quantitative strip hypothesis is imposed on the phase density, not on $S$ as a function of the original real argument.

\Needspace{5\baselineskip}
\section{9. Further questions}

The finite-loss strip problem remains open here. For a prescribed $\sigma$ and positive $\delta$, how does the exact envelope depend on $B$ among bounds that admit that loss? The Fourier cutoff in \eqref{eq:7.2} need not solve the extremal problem.

Proposition~6.4 treats the lower endpoint of the loss range. At the other end, how small must the gap be for the asymptotic upper bound in \eqref{eq:6.1} to hold uniformly as $\delta\uparrow\delta_*$ for $K\le4$ or $\delta\to\infty$ for $K>4$?

\Needspace{5\baselineskip}
\section{AI assistance}

This paper grew out of an appendix to an unpublished survey draft. ChatGPT (GPT-6.3 Astra), including work in Codex, developed and checked arguments, investigated prior work, drafted and revised the text, and performed numerical and notation checks. It supplied the quantile proof of the loss range, the exact-loss smoothing argument, the direct logarithmic comparison, the borderline expansion at $K=3$, the weighted Fourier estimate and the proof of sharpness at fixed product. It generalized the uniform coefficient to arbitrary positive budgets and derived its limiting behavior.

Claude Opus 5.6 provided AI review of the earlier survey drafts. It proposed the tent formula, the comparison by convexity and signed tails, the optimal coefficient at budget $1/6$, the integrated tent inequality, both small-loss equivalents, the Fourier cutoff argument, the implicit finite-loss estimate and the reduction to metric ratios. It suggested relevant literature, the weighted Hilbert space and a correction to the tail calculation. In its AI review of the standalone manuscript, Claude Opus 5.6 proposed the global extension of Proposition~6.1 and the sharp stability exponent in Theorem~6.2, with proof arguments for both. ChatGPT checked and developed the proofs, including the Jensen estimate, the limiting trough case and the exact-loss analytic stability construction, and revised the literature comparison and notation using Codex. Claude Opus 5.6 also proposed the optimal asymptotic constant in \eqref{eq:6.1}, a two-sided translation argument and a single localized perturbation with mass compensation. ChatGPT developed the level-set proof of \eqref{eq:6.4}, the connectedness argument and the construction using a single downward tent with compensation on a separate subarc.

Claude Opus 5.6 proposed the small-loss threshold $1/3$, its explanation through the cost of a negative trough and the analytic counterexamples. ChatGPT derived the finite bound in Lemma~6.3, the exact trough threshold and its next-order expansion in Proposition~6.4, and checked the numerical examples using Codex. Claude Opus 5.6 reviewed the formatting. ChatGPT used Codex to prepare, revise and check the LaTeX source and PDF.

\Needspace{6\baselineskip}
\phantomsection

\end{document}